\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sum-Avoiding Subsets and Ordered Midpoints},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\rad}{rad}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\greenpaper}{\href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{\emph{100 open problems}}}
\title{Sum-Avoiding Subsets and Ordered Midpoints}
\author{Samuel Korsky}
\date{January 3, 2027}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that for some absolute $c>0$ and all sufficiently large $n$, every set $A$ of $n$ integers contains a subset of size at least $\exp((\log n)^c)$ in which the sum of any two distinct elements lies outside $A$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $A$ be a finite set of integers. We say that $S\subseteq A$ is \emph{sum-avoiding in $A$} if $x+y\notin A$ for every two distinct elements $x,y\in S$. Write $M(A)$ for the largest cardinality of such a set and put $m(n)=\min_{|A|=n}M(A)$. Erd\H{o}s and Moser asked how fast $m(n)$ grows.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for all sufficiently large $n$,
\[
m(n)\ge \exp\!\left((\log n)^c\right).
\]
\end{theorem}

The upper half of $\{1,\ldots,n\}$ is sum-avoiding. Can we always take a positive proportion of $A$? If we only require $x+y\notin S$, a theorem of Erd\H{o}s~\cite{erdos} gives $|S|\ge n/3$ whenever $0\notin A$. In our problem even the elements we discard are forbidden as sums. The restriction to distinct summands is essential. All of $\{1,2,4,\ldots,2^{n-1}\}$ is sum-avoiding, but if we also forbid doubles we can keep only the largest element.

In 1965, Erd\H{o}s~\cite[p.~187]{erdos} wrote that he and Moser had proved $m(n)\to\infty$ and credited Klarner with the observation that $m(n)\gg\log n$. The original question concerned real numbers. As Choi~\cite{choi} observed, this gives the same problem. Write the elements of $A$ in a basis for their rational span and clear denominators. Sending each resulting integer vector $(a_0,\ldots,a_k)$ to $a_0+a_1N+\cdots+a_kN^k$ preserves distinctness and all relations $x+y=z$ in both directions for large $N$. Indeed, each nonzero polynomial arising from $x-y$ or $x+y-z$ has only finitely many roots.

Choi~\cite{choi} showed that $m(n)\le n^{2/5+o(1)}$, and Baltz, Schoen and Srivastav~\cite{bss} improved this to $O((n\log n)^{2/5})$. In 2005, Ruzsa~\cite{ruzsa} gave a construction showing that for some absolute $C>0$,
\[
m(n)\le \exp\!\left(C\sqrt{\log n}\right).
\]
Thus $m(n)$ grows more slowly than any positive power of $n$. Together with Theorem~\ref{thm:main}, Ruzsa's bound gives $\log\log m(n)\asymp\log\log n$.

In the other direction, Choi's greedy argument gives $m(n)\ge\log_2 n-O(1)$, and Ruzsa's refinement gives $m(n)\ge2\log_3 n-O(1)$. Sudakov, Szemer\'edi and Vu~\cite{ssv} were the first to show that $m(n)/\log n\to\infty$. A key step in their argument was to find $k$ distinct integers together with all their pairwise midpoints in a dense set of integers. Such a collection is called a $k$-configuration. To see the connection, put $B=\{b\in A:2b\notin A\}$. If $x_1,\ldots,x_k$ and all their pairwise midpoints belong to $B$, then $\{x_1,\ldots,x_k\}$ is sum-avoiding in $A$, since $x_i+x_j$ is twice an element of $B$ for $i\ne j$.

Dousse~\cite{dousse} and Shao~\cite{shao} obtained successively stronger bounds for $k$-configurations, the latter giving $m(n)\ge(\log n)(\log\log n)^{1/2-o(1)}$. Sanders~\cite{sanders} bypassed the problem of finding $k$-configurations and proved that $m(n)\ge(\log n)^{1+\gamma}$ for some absolute $\gamma>0$. Building on the work of Kelley and Meka~\cite{km} on three-term arithmetic progressions, Beker~\cite{beker} obtained bounds for $k$-configurations which give the same conclusion for every fixed $\gamma<1/68$. Zhi~\cite{zhi} extended this range to $\gamma<1/36$.

In his list of open problems, Green~\cite[Problem~2]{green} asked whether one can always take $|S|\ge(\log n)^{100}$ for sufficiently large $n$. In our previous paper~\cite{korsky} we proved that
\[
m(n)\ge\exp\!\left(c_0(\log\log n)^2\right)
\]
for some absolute $c_0>0$. This answers Green's question with any fixed exponent in place of $100$. We left open whether one could replace $(\log\log n)^2$ in the exponent by a positive power of $\log n$. Theorem~\ref{thm:main} does this.

It is worth giving Ruzsa's construction, following the account in~\cite{ssv}, since it suggests how to use midpoints in the lower bound. Take $d=\lceil\sqrt{\log n}\rceil$ and put
\[
B_t=\{u\in\Z^d:\|u\|_2^2\le t\},\qquad A_r=\bigcup_{i=0}^r\{2^iu:u\in B_{r-i}\}.
\]
Choose $r$ least with $|A_r|\ge n$. Since $B_{dt^2}$ contains $\{1,\ldots,t\}^d$ for every positive integer $t$, we have $r\le d\lceil n^{1/d}\rceil^2=\exp(O(\sqrt{\log n}))$. Keep any $n$ vectors including all the doubles of vectors in $A_{r-1}$. This is possible by minimality of $r$.

If distinct $u,v\in B_{r-i}$ agree coordinatewise modulo two, their midpoint is an integer vector of squared length strictly less than $r-i$. Hence
\[
2^iu+2^iv=2^{i+1}\frac{u+v}{2}\in\{2^{i+1}w:w\in B_{r-i-1}\}.
\]
All vectors on the right were kept. Thus a sum-avoiding set takes at most $2^d$ vectors from each layer, giving at most $(r+1)2^d=\exp(O(\sqrt{\log n}))$ in all. The projection above gives the same example in the integers.

We use the same identity in the other direction. As in~\cite{korsky}, write each positive element of $A$ as $2^iu$ with $u$ odd and label $u$ by the largest such $i$. If $u$ and $v$ have label $i$ and $u\equiv v\pmod 4$, then $2^iu+2^iv\in A$ forces $(u+v)/2$ to have a higher label. In~\cite{korsky} we found independent sets in several regions and combined them. Here we keep just one region at each step and discard half the labels. The difficulty is that the discarded elements may still occur as midpoints.

\section{An ordered midpoint graph}
\label{sec:graph}

Let $G$ be a finite abelian group of odd order, so that every pair of elements has a unique midpoint. Let $H\subseteq G$ and give each $x\in H$ an integer label $f(x)$. We also allow a set $F\subseteq G$ of forbidden midpoints. Join distinct $x,y\in H$ if
\[
f(x)=f(y)\qquad\text{and}\qquad \frac{x+y}{2}\in F\cup\{z\in H:f(z)>f(x)\}.
\]
Write $b(H,F)$ for the independence number of this graph, leaving the labeling implicit.

\begin{proposition}\label{prop:graph}
Let $d$ be a sufficiently large integer and put $K=2^d$. If $\log|G|\ge d^{50}$ and $|H|\ge |G|/4$, then $b(H,\varnothing)\ge K$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:graph}]
We include the reduction from~\cite[Section~2]{korsky}. Put $n=|A|$ and $k=M(A)$. We may assume $k\le n^{1/4}$, since otherwise we are done. After replacing $A$ by $-A$ if necessary, its positive part $Y$ has size at least $(n-1)/2$.

Partition $Y$ according to the exact power of two dividing each element. The largest elements of the classes form a sum-avoiding set in $A$. Indeed, the sum of two of them has the smaller of their two $2$-adic valuations and exceeds the largest element of that class. There are therefore at most $k$ classes. Let $T$ be the set of odd parts of elements of $Y$ and put $f(u)=\max\{i:2^iu\in Y\}$ for $u\in T$. Each odd part occurs at most once in each class, so $|T|\ge(n-1)/(2k)$.

Put $m=2|T|-1$. For $\xi$ chosen uniformly in $[0,1]$, let $\ell(u)=\lfloor m\xi u\rfloor$ and map $u$ to the residue of $\ell(u)$ modulo $m$. For distinct $u,v$ the probability of a collision is at most $2/m$, since $\xi(u-v)$ must be within $1/m$ of an integer. The expected number of colliding pairs is at most $|T|(|T|-1)/m<|T|/2$. Deleting at most one element per colliding pair leaves distinct residues, so we may fix $\xi$ for which the image $H\subseteq\Z/m\Z$ has size at least $|T|/2>m/4$. At each occupied residue keep a representative of highest label and give the residue that label.

Consider an independent set of residues of one label $i$. Keep the representatives with the most frequent value of $(u\bmod 4,\ell(u)\bmod 2)$, losing a factor of at most four. Suppose that $2^iu+2^iv\in A$ for distinct retained $u,v$. Then $w=(u+v)/2$ is odd and $2^{i+1}w\in Y$, so $w\in T$ and $f(w)\ge i+1$. Since $\ell(u)$ and $\ell(v)$ have the same parity,
\[
\ell(w)=\left\lfloor\frac{m\xi u+m\xi v}{2}\right\rfloor=\frac{\ell(u)+\ell(v)}2.
\]
Thus the midpoint residue has label at least $i+1$, contradicting independence.

The retained integers $2^iu$ form a sum-avoiding subset of $A$. Hence each of at most $k$ labels contributes at most $4k$ vertices to an independent set. Taking $d=\lfloor(\log m)^{1/50}\rfloor$ in Proposition~\ref{prop:graph} gives $4k^2\ge 2^d$. Since $m>n^{1/2}$ for large $n$, this gives $\log k\gg(\log n)^{1/50}$.
\end{proof}

We describe the proof of Proposition~\ref{prop:graph}. Suppose $b(H,F)<K$. There are fewer than $K$ labels, since we can choose one vertex of each label. Also, in any set of $N\ge 2K$ vertices the average degree is at least $N/K-1$ by Tur\'an's theorem. Thus two vertices chosen independently and uniformly from this set form an edge with probability at least $1/(2K)$.

Split the labels into two consecutive halves and let $X$ consist of the vertices with labels in the upper half. The graphs on the two parts are precisely the graphs given by
\[
(X,F)\qquad\text{and}\qquad(H\setminus X,F\cup X).
\]
Indeed, a midpoint in $X$ has higher label than every vertex in the lower half. In either case we may further enlarge the forbidden set and still have independence number less than $K$.

We will halve the number of labels $d$ times, keeping the vertices dense and the forbidden set sparse on a translate of a Bohr set. Once only one label remains, every edge has its midpoint in the forbidden set. We will then have too few edges.

How do we choose which half to keep? Every edge in $X$ has its midpoint in $X\cup F$. The lemma in Section~\ref{sec:cover} will give us, for almost every $x\in X$ in our region, a translate on which $X\cup F$ is dense. If $F$ is sparse on one of these translates, we can keep $X$. Otherwise we want to show that $X$ is small enough to add to $F$.

Suppose for simplicity that the densities of $F$ on these translates have mean at most $\eta$. If we allow $F$ to have density $\eta'$ at the next step, Markov's inequality bounds the proportion of translates exceeding this by $\eta/\eta'$. To make this bound at most $\eta'$ we would need $\eta\le(\eta')^2$. Repeating this loss $d$ times would make the initial tolerance too small.

The useful observation is that if a local average is large at a point, it is also large nearby. Thus the set where the average exceeds $\eta'$ has a small neighborhood. We keep this set separate and can avoid it later by choosing a translate disjoint from it. The difficulty is that different averages may involve different Bohr sets. The random choice of thresholds in Section~\ref{sec:thresholds} lets us control how many of these neighborhoods we have to avoid at once.

\section{A covering lemma}
\label{sec:cover}

For a nonempty finite set $P$ put $d_P(A)=|A\cap P|/|P|$. All random choices from finite sets are uniform and independent unless otherwise specified. All logarithms are natural unless a base is indicated.

We recall a few facts about Bohr sets from Schoen and Sisask~\cite[Section~4]{ss}. For a nonempty set $\Gamma$ of characters of $G$ and $r>0$, put
\[
B=B(\Gamma,r)=\{x\in G:|1-\gamma(x)|\le r\text{ for every }\gamma\in\Gamma\},\qquad B_s=B(\Gamma,sr).
\]
The rank of $B$ is $|\Gamma|$ and its radius is $\rad(B)=r$. We have $B_s+B_t\subseteq B_{s+t}$. Write $2\cdot U=\{2u:u\in U\}$ for any $U\subseteq G$. The Bohr set $2\cdot B$ has the same radius as $B$ and its characters are the maps $x\mapsto\gamma(x/2)$ for $\gamma\in\Gamma$.

For $r\le1$ we have $|B|\ge(r/8)^{|\Gamma|}|G|$. We say that $B$ is regular if
\[
\left|\frac{|B_{1+s}|}{|B|}-1\right|\le12|\Gamma||s|\qquad\left(|s|\le\frac{1}{12|\Gamma|}\right).
\]
There is always a regular radius in $[r/2,r]$ for the same set of characters.

Fix $d$ and $K$ as in Proposition~\ref{prop:graph}. Put
\[
\delta=K^{-100},\qquad \eta=\delta^{d^3(d+1)},\qquad \lambda=\eta^2.
\]
We will only use ranks at most $d^{40}$. For any regular $B$ of such rank and any $v\in B_{10\lambda}$,
\begin{equation}\label{eq:shift}
\left|d_{v+B}(A)-d_B(A)\right|\le\eta.
\end{equation}
Indeed, $B$ and $v+B$ both lie in $B_{1+10\lambda}$, which has size at most $(1+\eta)|B|$.

The following lemma will be applied with $2\cdot U\subseteq X$ and $Z=X\cup F$. The point is that the density we obtain for $Z$ does not deteriorate as we remove elements from $U$.

\begin{lemma}\label{lem:cover}
Let $C$ be a regular Bohr set of rank at most $d^{39}$, let $U\subseteq C$ and let $Z\subseteq G$. Suppose that for every $V\subseteq U$ with $|V|\ge\eta|C|$,
\[
\Prob_{u,v\in V}\left[u+v\in Z\right]\ge\frac1{2K}.
\]
We can choose at most $K^6$ pairs $(z_\nu,W_\nu)$, each with $z_\nu\in U+C_{2\lambda}$ and $W_\nu\subseteq C_\lambda$ a regular Bohr set, so that all but at most $\eta|C|$ elements $u\in U$ satisfy
\[
d_{u+z_\nu+W_\nu}(Z)\ge K^{-5}
\]
for some $\nu$. Each $W_\nu$ is obtained from $C$ by adjoining at most $d^{25}$ characters and decreasing the radius by a factor of at most $\exp(O(d^5))$.
\end{lemma}

\begin{proof}
Let $V$ be the set of elements of $U$ still to be covered. As long as $|V|\ge\eta|C|$, we will find a single pair $(z,W)$ as in the statement for which
\begin{equation}\label{eq:average}
\E_{u\in V}\left[d_{u+z+W}(Z)\right]\ge\frac{K^{-4}}2.
\end{equation}
Since each density is at most one, at least a $K^{-5}$ fraction of $V$ has density at least $K^{-5}$. Removing these elements at each step takes at most $1+K^5\log(1/\eta)\le K^6$ steps.

We adapt the proof of~\cite[Lemma~5.1]{korsky}. The important difference is that $V$ may be very small compared with $Z$. Choose a regular Bohr set $D$ with the same characters as $C$ and radius between $\lambda/2$ and $\lambda$ times that of $C$. Put
\[
P=V+D,\qquad \beta=\frac{|V|}{|P|},\qquad R(t)=\Prob_{u\in V}\left[u+t\in Z\right].
\]
Since $P\subseteq C_{1+\lambda}$, we have $\beta\ge\eta/2$. For each $a\in D$ we have $V+a\subseteq P$. With $p=\log_K(1/\eta)=100d^3(d+1)$, Jensen's inequality gives
\[
\E_{x\in P}\left[R(x-a)^p\right]\ge\beta\,\E_{v\in V}\left[R(v)^p\right]\ge\beta\left(\E_{v\in V}\left[R(v)\right]\right)^p\ge\beta(2K)^{-p}\ge K^{-3p}.
\]

Put $L=\{t\in V+D_2:R(t)\ge K^{-4}\}$. We want large subsets of $P$ and $D$ almost all of whose differences lie in $L$. We use the sifting argument of Kelley and Meka~\cite{km}, following Beker~\cite[Lemma~A.3]{beker}. Choose $t_1,\ldots,t_p$ independently in $P$ and put
\[
M=\{x\in P:x+t_i\in Z\text{ for all }i\},\qquad A=\{a\in D:a+t_i\in V\text{ for all }i\}.
\]
For fixed $a\in D$ we have $V-a\subseteq P$, so $\Prob\left[a\in A\right]=\beta^p$. Conditional on $a\in A$, the points $a+t_i$ are independent and uniform in $V$. Thus for $x\in P$,
\[
\Prob\left[x\in M,\,a\in A\right]=\left(\beta R(x-a)\right)^p.
\]
Writing $b=d_P(M)$ and $b'=d_D(A)$ and averaging over $x,a$, we obtain
\[
\E\left[bb'\right]\ge\beta^p K^{-3p},\qquad \E\left[b'\right]=\beta^p.
\]
Outcomes with $b<K^{-5p}$ or $b'<\beta^p K^{-5p}$ contribute at most $2\beta^p K^{-5p}$ to $\E\left[bb'\right]$. Since $P-D\subseteq V+D_2$, pairs with $x-a\notin L$ have $R(x-a)<K^{-4}$ and contribute at most $\beta^p K^{-4p}$. This is less than $0.01$ times the contribution from outcomes meeting both bounds, so for some such outcome
\[
\Prob_{x\in M,\,a\in A}\left[x-a\in L\right]\ge0.99.
\]
Intersect $M$ with $a+L$ for a suitable $a\in A$, losing at most a $0.01$ fraction. We now have $|M|\le|L|$, and the probability is still at least $0.98$.

We use the almost-periodicity theorem of Schoen and Sisask~\cite[Theorem~5.4]{ss}, which builds on the method of Croot and Sisask~\cite{cs}. Choose a regular Bohr set $B$ with the same characters as $D$ and radius between $\lambda/2$ and $\lambda$ times that of $D$. Apply the theorem to $A,-M,L$ with auxiliary set $B$ itself and accuracy $1/4$. We have $|A+B|\le2|D|$ and $|L|\le|C_{1+2\lambda}|\le2|C|\le2|P|/\eta$, so
\[
a_1=\log\frac{2|A+B|}{|A|}=O(d^9),\qquad b_1=\log\frac{2|L|}{|M|}=O(d^5).
\]
The theorem gives a regular Bohr set $W$ obtained from $B$ by adjoining $O(a_1b_1^3)=O(d^{24})$ characters and decreasing its radius by a factor of at most $\exp(O(b_1+\log d))=\exp(O(d^5))$, such that
\[
\Prob_{x\in M,\,a\in A}\left[x-a+w\in L\right]\ge0.98-\frac14>\frac12\qquad(w\in W).
\]
Indeed, the probability on the left is $(\ind_A*\ind_{-M}*\ind_L)(w)/(|A||M|)$ with counting convolution.

By averaging, some $z=x-a\in V+D_2$ satisfies $\Prob_{w\in W}\left[z+w\in L\right]\ge1/2$. Thus
\[
\E_{u\in V}\left[d_{u+z+W}(Z)\right]=\E_{w\in W}\left[R(z+w)\right]\ge K^{-4}/2.
\]
This proves~\eqref{eq:average}, since $z\in V+C_{2\lambda}$ and $W\subseteq C_\lambda$.
\end{proof}

\section{Choosing thresholds}
\label{sec:thresholds}

We want to cover points where $\sum_i q_i(x)$ is large by sets of the form $\{x:q_i(x)>a_i\}$. Lowering $a_i$ covers more points but increases the bound $w_i/a_i$ we will get from Markov's inequality. The following lemma lets us use just one threshold for each $i$.

\begin{lemma}\label{lem:thresholds}
Let $q_1,\ldots,q_m$ be nonnegative functions on a finite set $Q$. Let $0<w_i\le1$ and put $S=\sum_i w_i$. For any $0<\alpha\le1$ and $T>0$ there are numbers $w_i\le a_i\le1$ such that
\[
\sum_i\frac{w_i}{a_i}\le S+3\alpha\sum_i w_i\log\frac1{w_i}
\]
and all but at most $3e^{-\alpha T}|Q|$ points $x\in Q$ with $\sum_i q_i(x)>S+T$ satisfy $q_i(x)>a_i$ for some $i$.
\end{lemma}

\begin{proof}
Choose independent $\xi_i$ uniformly in $[0,1]$ and put
\[
a_i=\min\{1,\max\{w_i,\xi_i/\alpha\}\}.
\]
Fix $x$ with $\sum_i q_i(x)>S+T$. If any $q_i(x)>1$, the point is always covered. Otherwise let $I=\{i:q_i(x)>w_i\}$. The terms outside $I$ contribute at most $S$, so $\sum_{i\in I}q_i(x)>T$. For $i\in I$ the event $\xi_i<\alpha q_i(x)$ ensures $q_i(x)>a_i$. The probability of missing $x$ is therefore at most
\[
\prod_{i\in I}(1-\alpha q_i(x))\le \exp\!\left(-\alpha\sum_{i\in I}q_i(x)\right)\le e^{-\alpha T}.
\]
On the other hand,
\[
\E\left[\frac{w_i}{a_i}\right]=(1-\alpha)w_i+\alpha\int_0^1\frac{w_i}{\max\{w_i,t\}}\,dt=w_i+\alpha w_i\log\frac1{w_i}.
\]
Apply Markov's inequality to the number of missed points and to $\sum_i(w_i/a_i-w_i)$. Each of the two desired bounds fails with probability at most $1/3$.
\end{proof}

\section{Proof of Proposition~\ref{prop:graph}}
\label{sec:iteration}

Recall that $K=2^d$, $\delta=K^{-100}$, $\eta=\delta^{d^3(d+1)}$ and $\lambda=\eta^2$. Put $\theta=d^{-3}$. We will write the forbidden set as
\[
F=E\cup\bigcup_{i=1}^m F_i.
\]
For $E$ we keep track only of its density. For each $F_i$ we specify a Bohr set $V_i$ about zero and measure the density of $F_i+V_i$. We allow the neighborhoods $V_i$ to have different sets of characters.

After $j$ steps our lower bound for the density of $H$ and upper bound for the density of $E$ will be
\[
h_j=2^{-j}K^{-9},\qquad \eta_j=\delta^{d^3(d+1-j)}.
\]
In particular $\eta_0=\eta$ and $(\eta_j/\eta_{j+1})^\theta=\delta$. This last identity will allow us to use Markov's inequality with two consecutive error tolerances.

Suppose Proposition~\ref{prop:graph} fails in $G$. Choose the largest integer $0\le j\le d$ for which the following is possible. We have a labeled set $H\subseteq G$ with at most $2^{d-j}$ labels, a forbidden set $F$ as above and $b(H,F)<K$. On a translate $P$ of a regular Bohr set $B=B(\Gamma,r)$ we require, writing $s_i=d_P(F_i+V_i)$,
\begin{equation}\label{eq:densities}
d_P(H)\ge h_j,\qquad d_P(E)\le\eta_j,\qquad m\le jK^7,
\end{equation}
\begin{equation}\label{eq:powers}
s_i\le\delta\quad(1\le i\le m),\qquad \sum_i s_i^\theta\le L_j:=jd^{10}.
\end{equation}
For $r_j=\exp(-jd^6)$ we require
\begin{equation}\label{eq:bohr}
r_j\le r\le1,\qquad |\Gamma|\le1+jd^{37},\qquad V_i=B(\Gamma\cup\Lambda_i,r_j),\qquad |\Lambda_i|\le d^{25}.
\end{equation}
All the sets $H,E,F_i$ are defined on the whole group. Only their densities are measured locally.

The counterexample satisfies~\eqref{eq:densities}--\eqref{eq:bohr} at $j=0$ with $P=G$, the trivial character, $r=1$, $E=\varnothing$ and $m=0$. All Bohr sets we use have rank at most $d^{40}$ and radius at least $\exp(-2d^7)$. Hence their sizes are at least $|G|\exp(-O(d^{47}))>\eta^{-10}$ by the hypothesis on $|G|$. At each step we can decrease the radius from $r_j$ by any fixed number of factors $\exp(O(d^5))$ and still have radius at least $r_{j+1}$.

The small power in~\eqref{eq:powers} serves two purposes. Multiplying $s_i$ by $K^{O(1)}$ multiplies $s_i^\theta$ by only $1+O(d^{-2})$. Also, each $s_i>\delta^6$ contributes nearly one to the sum, so we can avoid all the corresponding $F_i$ at once.

Mark the indices with $s_i>\delta^6$. There are at most $\delta^{-6\theta}L_j=O(d^{11})$ of them. Adjoin their $\Lambda_i$ to $\Gamma$ to obtain $\Gamma'$ and choose a regular Bohr set $C$ with characters $\Gamma'$ and radius in $[\lambda r_j/2,\lambda r_j]$.

For the unmarked indices put $A_i=F_i+V_i$ and $p_i=\max\{s_i,\eta\}$. Then
\begin{equation}\label{eq:floor}
\eta\le p_i\le\delta^6,\qquad \sum_i p_i^\theta\le L_j+1,
\end{equation}
since $m\le K^8$ and $\eta^\theta\le\delta$. For now include the index $0$ with $A_0=E$ and $p_0=\eta_j\le\delta^6$.

We can choose $o\in P$ outside all the marked $F_i+V_i$ such that
\begin{equation}\label{eq:origin}
d_{o+2\cdot C}(H)\ge0.9h_j,\qquad d_{o+2\cdot C}(A_i)\le\delta^{-1}p_i,\qquad \E_{y\in C}\left[d_{o+y+C}(A_i)\right]\le\delta^{-1}p_i
\end{equation}
for every remaining $i$, including $0$. Indeed, choose $o$ uniformly in $P$. All shifts of $o$ in~\eqref{eq:origin} lie in $C_2\subseteq B_{2\lambda}$. By~\eqref{eq:shift} the first density has mean at least $h_j-\eta$, so the first inequality holds with probability at least $h_j/20$. The other two quantities have mean at most $p_i+\eta\le2p_i$ each. By Markov's inequality and a union bound, the probability that either of the last two inequalities fails for some $i$ or that $o$ lies in a marked $F_i+V_i$ is $O(K^8\delta)=o(h_j)$.

Since $C_2\subseteq V_i$ for every marked $i$, the set $o+C_2$ misses all the marked $F_i$. Move these sets into $E$ and remove them from the list. This changes neither $F$ nor any of the averages in~\eqref{eq:origin}, where $A_0$ now denotes the enlarged $E$. Translating $H,E,F_i$ by $-o$ and carrying the labels along preserves the midpoint relation. We may now take $o=0$ in~\eqref{eq:origin}.

Put $Q=2\cdot C$. As $x$ runs through $Q$, the midpoint of $x$ and $2y$ runs through $y+C$. We therefore put $g_i(y)=d_{y+C}(A_i)$. Call $y\in G$ good if $g_i(y)\le\delta^{-3}p_i$ for all $i$, including $0$, and put $D=\{2y:y\text{ is not good}\}$. If $2u\in D+2\cdot C_\lambda$, then~\eqref{eq:shift} gives $g_i(u)>\delta^{-3}p_i-\eta\ge\delta^{-3}p_i/2$ for some $i$. By~\eqref{eq:origin} and Markov's inequality,
\begin{equation}\label{eq:bad}
d_Q(D+2\cdot C_\lambda)\le2(K^8+1)\delta^2\le\delta.
\end{equation}

If $j=d$, let $U$ consist of the good $u\in C$ with $2u\in H$. Then $|U|\ge h_d|C|/2\ge2K$. For each $y\in U$,
\[
\Prob_{u\in U}\left[u+y\in F\right]\le\frac{2}{h_d}\sum_i g_i(y)\le\frac{2}{h_d}(K^8+1)\delta^3<\frac1{2K}.
\]
There is only one label, so every edge in $2\cdot U$ has midpoint in $F$. This contradicts the edge bound in Section~\ref{sec:graph}.

Thus $j<d$. Split the labels into two consecutive parts of at most $2^{d-j-1}$ labels each and let $X$ be the set of vertices in the upper part. Let $U$ consist of the good $u\in C$ with $2u\in X$. If $V\subseteq U$ has size at least $\eta|C|\ge2K$, every edge in $2\cdot V$ has midpoint in $X\cup F$. The edge bound gives
\[
\Prob_{u,v\in V}\left[u+v\in X\cup F\right]\ge\frac1{2K}.
\]
Apply Lemma~\ref{lem:cover} with $Z=X\cup F$ to obtain at most $K^6$ pairs $(z_\nu,W_\nu)$. For $x\in G$ put
\[
R_\nu(x)=x/2+z_\nu+W_\nu.
\]
All but at most $\eta|Q|$ points $x\in (X\cap Q)\setminus D$ satisfy
\begin{equation}\label{eq:dense}
d_{R_\nu(x)}(X\cup F)\ge K^{-5}\qquad\text{for some }\nu.
\end{equation}
On the other hand, for every $\nu$ and every $i$, including $0$,
\begin{equation}\label{eq:mean}
\E_{x\in Q}\left[d_{R_\nu(x)}(A_i)\right]=\E_{w\in W_\nu}\left[g_i(z_\nu+w)\right]\le2\delta^{-3}p_i.
\end{equation}
Indeed, $x/2$ is uniform in $C$. For some good $y\in U$ we have $z_\nu+w\in y+C_{3\lambda}$, so~\eqref{eq:shift} gives $g_i(z_\nu+w)\le g_i(y)+\eta$.

We will either keep the lower half on $Q$ or keep $X$ on one of the translates $R_\nu(x)$. Both choices meet the rank and radius bounds in~\eqref{eq:bohr} at step $j+1$. The set $Q$ is regular, with the characters of $\Gamma'$ composed with halving. Each $W_\nu$ has the characters of $\Gamma'$ and at most $d^{25}$ others. Thus the rank increases by at most $O(d^{11})d^{25}+d^{25}\le d^{37}$. Also,
\[
r_{j+1}\le\lambda\rad(C),\qquad r_{j+1}\le\lambda\rad(W_\nu),
\]
since $\log(1/\lambda)=O(d^5)$ and the radius decreases by a factor of at most $\exp(O(d^5))$ in Lemma~\ref{lem:cover}.

To keep the lower half we need to forbid all of $X$. We will cover as much of $X$ as we can by sets with small neighborhoods on $Q$. If too much of $X$ remains uncovered, one of the translates in~\eqref{eq:dense} will let us keep the upper half.

For each set in this cover we use a neighborhood with the characters of $Q$, at most $d^{25}$ additional characters and radius $r_{j+1}$. First include $D$ with no additional characters. Its neighborhood lies in $2\cdot C_\lambda$, so~\eqref{eq:bad} applies.

For each $\nu$ include the set
\[
D_\nu=\{x\in G:d_{R_\nu(x)}(E)>\eta_{j+1}\}.
\]
Use the additional characters of $W_\nu$ composed with halving. The resulting neighborhood $N_\nu$ lies in $2\cdot(W_\nu)_\lambda$. Shifting $x$ by $v\in N_\nu$ translates $R_\nu(x)$ by $v/2$, so by~\eqref{eq:shift} the density of $E$ changes by at most $\eta$. It is therefore greater than $\eta_{j+1}/2$ throughout $D_\nu+N_\nu$. By~\eqref{eq:mean} with $i=0$,
\[
d_Q(D_\nu+N_\nu)\le4\delta^{-3}\frac{\eta_j}{\eta_{j+1}}=4\delta^{d^3-3}\le\delta.
\]
The sum of the $\theta$-powers of these densities is at most $K^6(4\delta^{d^3-3})^\theta=o(1)$. Each $D_\nu$ uses only the characters of its own $W_\nu$.

It remains to deal with the $F_i$. From now on we exclude the index $0$. For each $i$ put
\[
q_i(x)=\max_\nu\left(\frac{d_{R_\nu(x)}(F_i+(V_i)_{1/2})}{\delta}\right)^\theta,\qquad w_i=\left(\frac{p_i}{\delta^6}\right)^\theta,
\]
with an empty maximum taken to be zero. We reserve half the radius of $V_i$ for shifts. Taking the maximum lets us handle all the translates for a given $i$ with a single threshold.

By~\eqref{eq:floor} we have $0<w_i\le1$ and
\[
S=\sum_i w_i\le\delta^{-6\theta}(L_j+1)\le L_j+O(d^9),
\]
since $\delta^{-6\theta}=1+O(d^{-2})$ and $L_j\le d^{11}$. Apply Lemma~\ref{lem:thresholds} on $Q$ with $\alpha=d^{-4}$ and $T=d^{10}/2$. Since $\log(1/w_i)\le\theta\log(1/\eta)=O(d^2)$, the thresholds $w_i\le a_i\le1$ satisfy
\begin{equation}\label{eq:cost}
\sum_i\frac{w_i}{a_i}\le(1+O(d^{-2}))S\le L_j+O(d^9).
\end{equation}
Moreover, except for at most $3e^{-d^6/2}|Q|\le\eta|Q|$ points $x\in Q$,
\begin{equation}\label{eq:miss}
q_i(x)\le a_i\text{ for every }i\qquad\Longrightarrow\qquad\sum_i q_i(x)\le S+T\le L_{j+1}.
\end{equation}

For each $i$ include $F'_i=F_i\cup\{x\in G:q_i(x)>a_i\}$ in the cover. For its neighborhood $V'_i$ use the additional characters $\Lambda_i$ composed with halving. Then $v\in V'_i$ implies $v/2\in(V_i)_{1/2}$ and hence $v\in V_i$. It follows that
\[
F'_i+V'_i\subseteq A_i\cup\{x\in G:\max_\nu d_{R_\nu(x)}(A_i)>\delta a_i^{1/\theta}\}.
\]
Indeed, translating $R_\nu(x)$ by $v/2$ takes it to $R_\nu(x+v)$ and takes every point of $F_i+(V_i)_{1/2}$ into $A_i=F_i+V_i$. By~\eqref{eq:origin}, \eqref{eq:mean} and Markov's inequality,
\[
d_Q(F'_i+V'_i)\le\delta^{-1}p_i+\frac{2K^6\delta^{-3}p_i}{\delta a_i^{1/\theta}}\le\frac{\delta^{-5}p_i}{a_i^{1/\theta}}=\delta\left(\frac{w_i}{a_i}\right)^{1/\theta}\le\delta.
\]

Let $Y$ be the union of $D$, the $D_\nu$ and the $F'_i$. There are at most $m+1+K^6\le(j+1)K^7$ sets. Each has density at most $\delta$ after adding its neighborhood. By~\eqref{eq:cost} the sum of their densities raised to the power $\theta$ is at most
\[
1+o(1)+\sum_i\frac{w_i}{a_i}\le L_j+O(d^9)\le L_{j+1}.
\]

Suppose first that $d_Q(X\setminus Y)\le2\eta$. Put $E'=E\cup(X\setminus Y)$. Then
\[
d_Q(E')\le\delta^{-1}\eta_j+2\eta\le\eta_{j+1},\qquad d_Q(H\setminus X)\ge0.9h_j-\eta_{j+1}-K^8\delta\ge h_{j+1}.
\]
Since $E'\cup Y$ contains $F\cup X$ on the whole group, $b(H\setminus X,E'\cup Y)<K$. Thus the lower half on $Q$ contradicts the maximality of $j$.

Otherwise we can choose $x\in(X\cap Q)\setminus Y$ outside the two exceptional sets in~\eqref{eq:dense} and~\eqref{eq:miss}. Choose $\nu$ as in~\eqref{eq:dense} and put $R=R_\nu(x)$. Since $x\notin D_\nu$, we have $d_R(E)\le\eta_{j+1}$. For each $F_i$ take the characters of $W_\nu$ together with $\Lambda_i$ and radius $r_{j+1}$. Since the characters of $W_\nu$ include $\Gamma$, the resulting neighborhood $V_i^*$ lies in $(V_i)_{1/2}$. Thus
\[
d_R(F_i+V_i^*)\le\delta q_i(x)^{1/\theta}\le\delta,\qquad \sum_i d_R(F_i+V_i^*)^\theta\le\sum_i q_i(x)\le L_{j+1},
\]
where we used $x\notin F'_i$ for every $i$. Hence
\[
d_R(X)\ge K^{-5}-\eta_{j+1}-K^8\delta\ge h_{j+1}.
\]
Since $b(X,F)<K$, the upper half on $R$ also contradicts the maximality of $j$. This proves Proposition~\ref{prop:graph}.\qed

\emph{Remark.} The proof gives $\log m(n)\gg(\log n)^{1/50}$, so we may take $c=1/51$ in Theorem~\ref{thm:main}. We have not tried to optimize this constant.

\end{document}